\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Lb}{\bar\Lambda}
\newcommand{\Dinf}{D_\infty}

\title[Infinitely many perpendicular beams]{Infinitely many perpendicular beams in right triangles at all but countably many irrational angles}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}

\begin{abstract}
In a right triangle almost every billiard trajectory leaving a leg perpendicularly is periodic (Cipra, Hanson and Kolan),
so the leg is covered, up to a null set, by the bases of countably many periodic strips (\emph{beams}). We show that when
the acute angle $\alpha$ is an irrational multiple of $\pi$, the leg opposite $\alpha$ carries infinitely many of them whenever $4\cos^2\alpha$ is
not a unit of the ring $\Z[4\cos^2\alpha]$. This holds at all but countably many $\alpha$: whenever $\cos\alpha$ is
transcendental, and also at many algebraic angles, every Pythagorean angle among them. Troubetzkoy (2005) asserted
infinitely many beams for $\alpha \in (\pi/4, \pi/3)$; the theorem gives them there and at every other irrational angle
outside the countable set of unit angles, and some of these exceptions are genuine. As a consequence, if moreover $\cos^2\alpha$ is
rational then at least one of the two legs carries infinitely many beams. The proof folds the unfolded triangle into a
half-plane with one transverse boundary segment and cone points of angle~$\pi$. A finite family of beams would then tile
the leg by symmetric \emph{fans}, each centred at the height of a cone point. Twice those heights all lie in the ideal of
$\Z[4\cos^2\alpha]$ generated by $4\cos^2\alpha$, and the tiling forces $1$ into that ideal.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a right triangle with right-angle vertex $R$ and acute angle $\alpha$ at the vertex $O$, and let $L_1 = RA$
be the leg opposite $O$. Shoot a billiard trajectory from a point of $L_1$ perpendicularly into $T$. If it later hits a
side perpendicularly, it retraces its path and is periodic. Cipra, Hanson and Kolan \cite{CHK} proved that this happens
for almost every starting point, in every right triangle (see also \cite[Thm.~7.5]{Tab}). A periodic trajectory comes
with an open strip of parallel trajectories hitting the same sides in the same order. So, up to a null set, $L_1$ is
covered by the bases of countably many maximal such strips. We call them the \emph{beams} of $L_1$ and write $n(\alpha)
\in \{1, 2, \dots, \infty\}$ for their number (Definition~\ref{def:n}).

When $\alpha/\pi$ is rational the unfolding is a compact translation surface and $n(\alpha)$ is finite, with at most
$2Q + 1$ beams when $2\alpha/\pi = P/Q$ \cite[Prop.~3.4]{Orph}. When $\alpha/\pi$ is irrational the unfolding has infinite
area, and one expects infinitely many beams. Cipra, Hanson and Kolan already observe that a non-periodic perpendicular
trajectory would be a limit of periodic trajectories of longer and longer period \cite[p.~2070]{CHK}, so its existence
would force $n(\alpha) = \infty$. They leave open whether such trajectories exist, and report computational evidence
that their number may be $0$ or $1$. In Troubetzkoy's language \cite{Tro05}, finiteness of $n(\alpha)$ means
that the first-return map to the perpendicular level of the invariant surface is an interval exchange on finitely many
intervals. On a compact translation surface such a first return is always a finite interval exchange; on the
infinite-area surfaces of irrational polygons no general theory decides when it is, and right triangles are the simplest
test case. A finite return map would mean that the perpendicular periodic cylinders through $L_1$ have finite total area,
so that a part of infinite area of the invariant surface is never reached by a trajectory leaving $L_1$ perpendicularly.
Our result is:

\begin{theorem}\label{thm:main}
Let $\alpha/\pi \notin \Q$ and $\sigma := 4\cos^2\alpha$. If $n(\alpha) < \infty$, then $\sigma$ is a unit of the ring
$\Z[\sigma]$. Equivalently, the leg $L_1$ carries infinitely many perpendicular beams whenever $4\cos^2\alpha$ is not a
unit of $\Z[4\cos^2\alpha]$.
\end{theorem}

A unit $\sigma$ is algebraic, so Theorem~\ref{thm:main} gives $n(\alpha) = \infty$ at all but countably many angles.
\cite[Lemma~12]{Tro05} states that the return map is not a finite interval exchange for the leg adjacent to the smaller
acute angle when that angle lies in $(\pi/6, \pi/4)$, i.e.\ $n(\alpha) = \infty$ for $\alpha \in (\pi/4, \pi/3)$.
Theorem~\ref{thm:main} gives this on that interval and at every other irrational angle, except at the countably many at
which $\sigma$ is a unit; at two of these, both in $(\pi/4, \pi/3)$, the conclusion of Lemma~12 fails:
there $n(\alpha) = 8$ and $10$ (Proposition~\ref{prop:L12}). So the exceptions are genuine; an infinite
family of angles with $n(\alpha) = 2$ is constructed in \cite{FPA}. Theorem~\ref{thm:main} does not decide whether non-periodic
perpendicular trajectories exist: it shows that the periodic ones form infinitely many beams, by a different route than
the one Cipra, Hanson and Kolan describe.

The unit condition is explicit. If $\sigma$ is transcendental, $\Z[\sigma]$ is a polynomial ring and $\sigma$ is not a
unit. If $\sigma$ is algebraic with primitive integer minimal polynomial $a_d x^d + \dots + a_1 x + a_0$, then $\sigma$
is a unit of $\Z[\sigma]$ if and only if $a_0 = \pm 1$. Indeed, if $a_0 = \pm1$ then $\sigma^{-1} = \mp(a_d\sigma^{d-1}
+ \dots + a_1)$. Conversely, if $\sigma g(\sigma) = 1$ with $g \in \Z[x]$, then the minimal polynomial divides $x g(x)
- 1$, and by Gauss's lemma its constant term divides $-1$.

\begin{corollary}\label{cor:cases}
Let $\alpha/\pi \notin \Q$. Then $n(\alpha) = \infty$ in each of the following cases:
\begin{enumerate}
\item $\cos\alpha$ is transcendental; in particular for Lebesgue-almost every $\alpha$, and for a dense $G_\delta$ set;
\item $\cos^2\alpha$ is rational and $4\cos^2\alpha$ is not the reciprocal of an integer; for instance every Pythagorean angle ($\cos\alpha = 4/5$ gives $\sigma = 64/25$), which is an irrational multiple of $\pi$
by Niven's theorem;
\item $\sigma$ is an algebraic integer whose norm is not $\pm 1$.
\end{enumerate}
\end{corollary}

Applying Theorem~\ref{thm:main} to the other leg $L_2 = RO$ exchanges $\alpha$ and $\pi/2 - \alpha$, which replaces
$\sigma$ by $4\sin^2\alpha = 4 - \sigma$. The ring $\Z[4 - \sigma] = \Z[\sigma]$ is unchanged.

\begin{corollary}\label{cor:twolegs}
Let $\alpha/\pi \notin \Q$. If both legs of $T$ carry only finitely many perpendicular beams, then $\varepsilon := 4\cos^2
\alpha$ and $\eta := 4\sin^2\alpha$ are units of $\Z[\varepsilon]$ with $\varepsilon + \eta = 4$. In particular, if
$\cos^2\alpha$ is rational, at least one leg carries infinitely many beams.
\end{corollary}

\begin{proof}
The first statement is Theorem~\ref{thm:main} applied to both legs. If $\varepsilon = a'/b'$ in lowest terms, then
$\Z[\varepsilon] = \Z[1/b']$, whose units are $\pm$ the products of primes dividing $b'$. So $\varepsilon$ is a unit iff
$a' = 1$, and $\eta = (4b' - a')/b'$ is a unit iff $4b' - a' = 1$. Both together would force $4b' = 2$.
\end{proof}

\begin{example}
At $\cos\alpha = 1/4$ (an irrational multiple of $\pi$, by Niven's theorem) we have $\sigma = 1/4$, a unit of $\Z[1/4]$, so Theorem~\ref{thm:main} says nothing about $L_1$. But
$4\sin^2\alpha = 15/4$ is not a unit, so $L_2$ carries infinitely many beams. Similarly, if $4\cos^2\alpha =
(1+\sqrt5)/2$ (a unit), then $4\sin^2\alpha = (7 - \sqrt5)/2$ has norm $11$, so again $L_2$ has infinitely many beams.
Here $\alpha/\pi$ is irrational, because $2\cos 2\alpha = (\sqrt5 - 3)/2 \approx -0.382$ is not twice the cosine of a rational
multiple of~$\pi$: the quadratic irrationals among the $2\cos(2\pi k/n)$ are $\pm\sqrt2$, $\pm\sqrt3$ and $(\pm1\pm\sqrt5)/2$.
\end{example}

\subsection*{The idea} Section~\ref{sec:fold} quotients the unfolding $\Sigma$ of $T$ by the four symmetries that
preserve the perpendicular line field. The result, $\Dinf$, is a half-plane whose only boundary segment transverse to
the beam is $L_1$ itself. Its only interior singularities are cone points of angle $\pi$ (\emph{poles}), one at the
right-angle vertex of each \emph{lune}, a pair of triangles glued along both legs. A beam trajectory is a leaf of the horizontal foliation of $\Dinf$, running from $L_1$
back to $L_1$. Each such leaf, together with the segment of $L_1$ between its ends, bounds a disc, and Gauss--Bonnet puts
exactly one pole inside. Hence the return map is a reflection $s \mapsto 2c - s$ about the height $c$ of that pole
(Section~\ref{sec:fans}). If there are finitely many beams, $L_1$ is tiled by finitely many such symmetric intervals,
which gives the identity $1 = \sum_k \pm 2c_k$. Section~\ref{sec:heights} shows that twice the height of every image of
$R$ lies in $\sigma\Z[\sigma]$.

\section{The folded surface}\label{sec:fold}

Place $R = 0$, $A = i$, $O = -\cot\alpha$, so that $L_1 = [0, i]$ is vertical, $L_2$ is horizontal and the hypotenuse
$H = OA$ makes the angle $\alpha$ with $L_2$. Perpendicular trajectories from $L_1$ start horizontally. Throughout,
$\alpha/\pi \notin \Q$, and we write $u := e^{2i\alpha}$.

\begin{definition}\label{def:n}
For $s \in (0,1)$, let $w(s)$ be the sequence of sides hit by the trajectory leaving $is \in L_1$ horizontally, up to
and including its first perpendicular return to $L_1$, if this return happens before any vertex is hit. A \emph{beam} is
a maximal open interval of $s$ on which $w(s)$ is defined and constant, and $n(\alpha)$ is the number of beams.
\end{definition}

Let $G \subset O(2)$ be the group generated by the linear reflections $r_0, r_{\pi/2}, r_\alpha$ in lines at angles $0$,
$\pi/2$, $\alpha$; its rotations are generated by $\pi$ and $2\alpha$. The unfolding $\Sigma$ consists of copies $gT$,
$g \in G$, with the side $S$ of $gT$ glued to the side $S$ of $g r_S T$, where $r_S \in \{r_{\pi/2}, r_0, r_\alpha\}$ is the linear
reflection parallel to $S$ (for $S = L_1, L_2, H$). Billiard
trajectories in a fixed direction are the straight lines of $\Sigma$. The group
\[ V_4 := \{\pm 1, r_0, r_{\pi/2}\} \subset G \]
maps the horizontal line field to itself, and acts on $\Sigma$ by left multiplication. Hence the horizontal foliation
descends to $\Dinf := \Sigma / V_4$, whose cells are the cosets $V_4 g$. A side $S$ of the cell $V_4 g$ is a \emph{fold}
(a boundary segment of $\Dinf$) iff $g r_S g^{-1} \in V_4$.

\begin{lemma}\label{lem:chain}
The cosets of $V_4$ are indexed by $j \in \Z$, cell $j$ being
\[ \{\mathrm{rot}(2j\alpha),\ \mathrm{rot}(\pi + 2j\alpha),\ r_{-j\alpha},\ r_{\pi/2 - j\alpha}\}. \]
Cell $j$ is glued to cell $-j$ across $L_1$ and $L_2$, and to cell $-j-1$ across
$H$. Consequently (Figure~\ref{fig:chain}):
\begin{enumerate}
\item the only folds are $L_1$ and $L_2$ of cell $0$; write $\Lb$ for $L_1$ of cell $0$, the only fold transverse to
the horizontal foliation;
\item all corners $O$ are identified to one point, as are all corners $A$, each of infinite total angle; we delete these
two points;
\item for $j \geq 1$ the cells $j$ and $-j$ form a \emph{lune} glued along $L_1 \cup L_2$, whose corner at $R$ is an
interior cone point of angle $\pi$, the pole $p_j$; these are the only interior singularities;
\item $\Dinf$ is the chain $T_0 \,|_H\, T_{-1} \,\|\, T_1 \,|_H\, T_{-2} \,\|\, T_2 \,|_H \cdots$ and is homeomorphic
to a closed half-plane, with boundary $\Lb \cup L_2(T_0)$ (meeting at the corner $R$ of $T_0$, angle $\pi/2$).
\end{enumerate}
\end{lemma}

\begin{proof}
Use $r_a r_b = \mathrm{rot}(2(a-b))$ and $\mathrm{rot}(\varphi) r_\theta = r_{\theta + \varphi/2}$. The four listed
elements form a coset (multiply $\mathrm{rot}(2j\alpha)$ on the left by $V_4$), they exhaust $G$ as $j$ ranges over $\Z$,
and distinct $j$ give distinct cosets because $\alpha/\pi \notin \Q$. Right multiplication of $\mathrm{rot}(2j\alpha)$ by
$r_{\pi/2}$, $r_0$, $r_\alpha$ gives $r_{\pi/2 + j\alpha}$, $r_{j\alpha}$, $r_{(j+1)\alpha}$, which lie in cells $-j$,
$-j$, $-j-1$. A side is a fold iff it is glued to its own cell, i.e.\ $j = -j$ (so $j = 0$, for $L_1$ and $L_2$) or
$j = -j-1$ (never). In cell $0$, $L_1$ is vertical and $L_2$ horizontal. The gluings across $L_2$ and $H$ fix $O$, and
those across $L_1$ and $H$ fix $A$, so each of $O$, $A$ is a single point; its angle is a sum of infinitely many copies
of $\alpha$, resp.\ $\pi/2 - \alpha$. The corner $R$ is shared only by the two cells of a lune, giving angle $2 \cdot
\pi/2$; in cell $0$ it lies on the boundary. Each piece $T_0 \setminus\{O, A\}$ and each lune minus $\{O, A\}$ is a
closed strip, and the chain glues them into $[0,\infty) \times \mathbb{R}$. Away from $O$, $A$ the complex is locally
finite, so the cell topology and the metric topology agree.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.9\textwidth]{fig1.pdf}
\caption{The folded surface $\Dinf$ of Lemma~\ref{lem:chain} (schematic). The triangle $T_0$ has two folds: $\Lb =
L_1(T_0)$, the only one transverse to the horizontal foliation, and $L_2(T_0)$. Across $H$ it is glued to the lune $T_{-1}
\cup T_1$, two triangles glued along both legs (dashed), whose right-angle vertex is the pole $p_1$, a cone point of
angle $\pi$. Each lune is glued across its other hypotenuse to the next. All copies of $O$, and all copies of $A$, are
one point each, of infinite angle, and are deleted.}
\label{fig:chain}
\end{figure}

\section{Leaves, the return map, and fans}\label{sec:fans}

For $s \in (0,1)$ let $\ell_s$ be the horizontal leaf of $\Dinf$ starting at height $s$ on $\Lb$. Unfolded, it is the
trajectory of Definition~\ref{def:n}, read up to the $V_4$-symmetry. It crosses non-fold sides as billiard reflections,
cannot meet the horizontal fold $L_2(T_0)$ transversally, and can end only on the transverse fold $\Lb$ or at a
singular point. A trajectory moving horizontally lies in cell $0$, so a perpendicular return to $L_1$ is exactly an
arrival at $\Lb$. So for $s$ in a beam, $\ell_s$ is a compact arc from $s$ to a point $J(s) \in \Lb$, and $J$ is an
isometric involution on the union of the beams.

\begin{lemma}\label{lem:nofix}
$J(s) \neq s$ for every $s$ in a beam.
\end{lemma}

\begin{proof}
If $J(s) = s$, the closed trajectory is invariant under time reversal, so halfway along it the velocity is reversed: a
perpendicular hit on a side, at no vertex. It is not on $L_1$, since that hit would be an earlier return. Starting
horizontally, the directions along the trajectory are $\equiv 2k\alpha \pmod \pi$. A perpendicular hit on $L_2$ needs
$2k\alpha \equiv \pi/2$, and one on $H$ needs $(2k-1)\alpha \equiv \pi/2 \pmod\pi$. Both are impossible when
$\alpha/\pi \notin \Q$.
\end{proof}

\begin{proposition}[Fans]\label{prop:fans}
Suppose $n(\alpha) < \infty$. Then $n(\alpha) = 2m$ is even, and there are heights $0 = e_0 < e_1 < \dots < e_m = 1$
and distinct poles $p_{(1)}, \dots, p_{(m)}$ such that, for each $k$, the prong of $p_{(k)}$ (its unique horizontal leaf)
lands on $\Lb$ at the height $c_k = (e_{k-1} + e_k)/2$, the two halves $(e_{k-1}, c_k)$ and $(c_k, e_k)$ are beams, and
$J(s) = 2c_k - s$ on them. In particular
\begin{equation}\label{eq:fan}
1 \;=\; \sum_{k=1}^m (-1)^{m-k}\, 2c_k .
\end{equation}
\end{proposition}

\begin{figure}[t]
\centering
\includegraphics[width=0.95\textwidth]{fig2.pdf}
\caption{One fan (Proposition~\ref{prop:fans}). (a) Schematic: the leaves from $(s, J(s))$ turn around the pole $p$ and
return to $\Lb$ at the mirror height, the prong of $p$ lands at the midpoint $c_p$, and $\ell_s$ together with $[s, J(s)]$
bounds the disc $\Delta_s$. (b) The development in the step \emph{U-turns}: cut along the prong, $\Delta_s$ develops onto
a rectangle whose top edge carries the two sides of the cut, meeting at $f(p)$. Going around $p$ is the rotation by $\pi$
about $f(p)$, which puts the height $c_p + v$ of the second half opposite $t = c_p - v$.}
\label{fig:fan}
\end{figure}

\begin{proof}
\emph{Coverage.} By \cite{CHK}, for almost every $s$ the perpendicular trajectory is periodic. It then returns to its own
initial state, so it hits $L_1$ perpendicularly, after a finite vertex-free word, and such a word is constant on an open
interval. So the $n(\alpha)$ beams have full measure. Their complement in $(0,1)$ is closed, null and a finite union of
intervals, hence finite: there are only finitely many singular heights.

\emph{One pole per arc.} Let $s$ lie in a beam, and write $[s, J(s)]$ for the segment of $\Lb$ between $s$ and $J(s)$,
non-degenerate by Lemma~\ref{lem:nofix}. The arc $\ell_s$ is a simple compact leaf with interior in the interior
of $\Dinf$. Together with $[s, J(s)]$ it bounds, by Lemma~\ref{lem:chain}(4), a compact disc $\Delta_s$ with
$\Delta_s \cap \partial\Dinf = [s, J(s)]$; being compact, $\Delta_s$ meets only finitely many cells, so it contains finitely many poles. Its boundary is
geodesic, with two corners of angle $\pi/2$, and its only possible singularities are poles, of curvature $\pi$ each.
Gauss--Bonnet ($\pi/2 + \pi/2 + \pi \cdot \#\{\text{poles}\} = 2\pi$) gives exactly one pole $p$ in $\Delta_s$.

\emph{Every leaf in $\Delta_s$ is finite.} Let $\gamma$ be a shortest path in $\Delta_s$ from $p$ to $\partial\Delta_s$.
It is a straight segment, since $\Delta_s$ has convex corners and no singularity other than $p$. If $\gamma$ is
horizontal it is the prong of $p$ and ends on $[s, J(s)]$. Otherwise, cut $\Delta_s$ along $\gamma$. The result is
compact, simply connected and cone-free, so it develops by an immersion $f$ into the plane. The two sides of the cut go
to opposite rays of a non-horizontal line $\lambda$ through $f(p)$, identified by the rotation $z \mapsto 2f(p) - z$.
The signed horizontal distance to $\lambda$ is strictly monotone along each horizontal segment and changes sign under
that rotation, so a leaf crosses $\gamma$ at most once. Each of its pieces has length at most
$\operatorname{diam} f(\Delta_s^{\mathrm{cut}})$. Hence every leaf of $\Delta_s$, the prong included, has finite length.
Since leaves do not cross $\ell_s$, every leaf of $\Delta_s$ ends on $[s, J(s)]$ or at $p$. In particular the prong of
$p$ lands at a height $c_p \in (s, J(s))$, and every other leaf from $(s, J(s))$ is regular.

\emph{U-turns.} Cut $\Delta_s$ along the prong instead and develop (Figure~\ref{fig:fan}). Normalise so that the half $[s, c_p]$ of $\Lb$ goes to
the vertical segment $\{0\} \times [s, c_p]$, with $f(p) = (-\ell, c_p)$, where $\ell$ is the length of the prong.
Going around $p$ is the rotation by $\pi$ about $f(p)$, so the other half $[c_p, J(s)]$ goes to the vertical segment
through $(-2\ell, c_p)$, the point of height $c_p + v$ going to $(-2\ell, c_p - v)$. The leaf from $t = c_p - v$ develops
to a horizontal segment at height $c_p - v$ ending on the image of $[s, J(s)]$. On the first half the only point at that
height is $t$ itself, which is excluded by Lemma~\ref{lem:nofix}; on the second half it is the point of height $c_p +
v$. So $J(t) = 2c_p - t$ for $t \in (s, c_p)$, and the same argument on the other half gives it on $(c_p, J(s))$. Letting
$t \to s$ within the beam of $s$, on which $J$ is continuous, gives $J(s) = 2c_p - s$: the prong lands at the midpoint of
$[s, J(s)]$.

\emph{The tiling.} For a regular $t$ write $p(t)$ for the pole in $\Delta_t$. If $t \in (s, J(s))$ is regular then
$\ell_t \subset \Delta_s$, so $\Delta_t \subset \Delta_s$ and $p(t) = p(s)$. The same holds for $t$ in the beam of $s$:
there $J$ is a single isometry, equal to $2c_p - {\cdot}$ near $s$, so the endpoint pairs of $\ell_s$ and $\ell_t$ are
nested and symmetric about $c_p$, and the inner arc, which cannot cross the outer one, lies in the outer disc. Hence
$I_p := \{t : p(t) = p\}$ is a union of beams, and $I_p \cup \{c_p\}$ is a union of open intervals symmetric about
$c_p$, i.e.\ an open interval symmetric about $c_p$. By the paragraph \emph{Every leaf in $\Delta_s$ is finite}, each of
its two halves consists of regular heights, so it is a single beam. Intervals of distinct poles are disjoint, and their union is the set of regular
heights together with the landing points of the prongs, whose complement is finite. So their closures tile $[0,1]$ as
$[e_{k-1}, e_k]$, $k = 1, \dots, m$, with $n(\alpha) = 2m$, $c_k = (e_{k-1}+e_k)/2$, $e_k = 2c_k - e_{k-1}$ and
$e_0 = 0$. Telescoping gives $e_m = \sum_k (-1)^{m-k} 2c_k$, and $e_m = 1$.
\end{proof}

\section{Heights of the poles}\label{sec:heights}

Let $\Gamma$ be the group of affine isometries of $\mathbb{C}$ generated by the reflections in the three side lines of
$T$:
\[ r_{L_1}(z) = -\bar z, \qquad r_{L_2}(z) = \bar z, \qquad r_H(z) = u\bar z + i(1+u). \]
The copies of $T$ visited by an unfolded trajectory are $gT$, $g \in \Gamma$, and the poles of $\Dinf$, developed from
$T_0 = T$ along any path, are points $g(R) = g(0)$.

\begin{lemma}[Pole heights]\label{lem:heights}
For every $g \in \Gamma$, $2\operatorname{Im} g(0) \in \sigma \Z[\sigma]$, where $\sigma = 4\cos^2\alpha$.
\end{lemma}

\begin{proof}
Every $g \in \Gamma$ has the form $g(z) = \lambda z + t$ or $\lambda \bar z + t$ with $\lambda \in \pm u^{\Z}$ and $t
\in i(1+u)\Z[u, u^{-1}]$. This holds for the generators, and the set is closed under composition: composing on the right
with $r_H$ adds $\lambda \cdot i(1+u)$ or $\lambda \cdot \overline{i(1+u)} = -\lambda u^{-1} \cdot i(1+u)$ to the
translation part, while $r_{L_1}$, $r_{L_2}$ add nothing. So $g(0) = i(1+u) \varphi(u)$ with $\varphi \in \Z[u, u^{-1}]$. Put $\omega :=
e^{i\alpha}$, so $u = \omega^2$, and $\kappa := \omega + \omega^{-1} = 2\cos\alpha$. Then $1 + u = \omega\kappa$, $1 + u^{-1} = \omega^{-1}\kappa$, and
\[ 2\operatorname{Im} g(0) = (1+u)\varphi(u) + (1+u^{-1})\varphi(u^{-1}) = \kappa\,\bigl(\omega \varphi(\omega^2) + \omega^{-1} \varphi(\omega^{-2})\bigr). \]
The bracket is a Laurent polynomial in $\omega$, invariant under $\omega \mapsto \omega^{-1}$, with only odd powers. So it is a
$\Z$-combination of the $\omega^{n} + \omega^{-n} = V_n(\kappa)$, $n$ odd, where $V_n(x) = 2T_n(x/2) \in \Z[x]$ is an odd polynomial,
$V_n(\kappa) = \kappa P_n(\kappa^2)$ with $P_n \in \Z[x]$. Hence $2\operatorname{Im} g(0) \in \kappa^2\Z[\kappa^2] = \sigma\Z[\sigma]$.
\end{proof}

The same arithmetic constrains single saddle connections, with no assumption on $n(\alpha)$.

\begin{proposition}[Heights of $A$ and $O$]\label{prop:AO}
Let $w = \rho_1 \rho_2 \cdots \rho_n$ be a word in $r_{L_1}, r_{L_2}, r_H$, with $\#_2(w)$ letters $r_{L_2}$. Then
$\operatorname{Im} w(A) = F_w(\sigma)$ and $\operatorname{Im} w(O) = \sigma G_w(\sigma)$ with $F_w, G_w \in \Z[X]$ and
$F_w(0) = (-1)^{\#_2(w)}$. Consequently:
\begin{enumerate}
\item if an image of $A$ and an image of $O$ under $\Gamma$ have the same height, then $\sigma$ is a unit of $\Z[\sigma]$; in
particular, if $\sigma$ is not a unit, the direction perpendicular to $L_1$ has no saddle connection from $A$ to $O$;
\item if an image of $A$ has the height of an image of $R$, or of an image $w'(A)$ with $\#_2(w) - \#_2(w')$ odd, then
$2 \in \sigma\Z[\sigma]$. In particular a perpendicular saddle connection from $A$ to $R$, or from $A$ to $A$ hitting $L_2$ an
odd number of times, forces $\sigma \mid 2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $g_j := \rho_1 \cdots \rho_j$, so that $g_0 T = T, g_1 T, \dots, g_n T$ are the copies of $T$ crossed by a path with this
word, and $g_j T$ is glued to $g_{j-1} T$ along the image of the side of $\rho_j$. Every side of $T$ contains $A$ or $O$
($L_1 \ni A$, $L_2 \ni O$, $H \ni A, O$); if $V$ is such a vertex on the side of $\rho_j$, then $g_j(V) = g_{j-1}(V)$. Inside a
copy, $g(O) - g(A) = \lambda_g(O - A)$, where $\lambda_g$ is the linear part of $g$, of the form $z \mapsto \pm u^k z$ or
$\pm u^k \bar z$, and $O - A = -\cot\alpha - i = -e^{i\alpha}/\sin\alpha$. So, step by step, one of $\operatorname{Im} g_j(A)$,
$\operatorname{Im} g_j(O)$ equals its predecessor and the other differs from it by $\pm \operatorname{Im} \lambda_{g_j}(O - A) =
\pm\sin((2m+1)\alpha)/\sin\alpha$ for some $m \in \Z$; which vertex, which sign and which $m$ depend only on the word. Since
$\sin((2m+1)\alpha)/\sin\alpha = \pm U_{|2m+1| - 1}(\cos\alpha)$, with $U_n$ the Chebyshev polynomials of the second kind, and $U_{2j}(\cos\alpha) = \sum_{i=0}^{j} (-1)^i
\binom{2j-i}{i} \sigma^{j-i}$, starting from $\operatorname{Im} A = 1$ and $\operatorname{Im} O = 0$ gives polynomials
$F_w, \tilde G_w \in \Z[X]$, depending only on $w$, with $\operatorname{Im} w(A) = F_w(\sigma)$ and $\operatorname{Im} w(O) = \tilde G_w(\sigma)$
for every $\alpha \in (0, \pi/2]$. At $\alpha = \pi/2$ we have $\sigma = 0$, $O = R = 0$, $u = -1$ and $r_H = r_{L_1}$, so
$\Gamma$ acts by $(x, y) \mapsto (\pm x, \pm y)$ with the sign of $y$ changed exactly by $r_{L_2}$: hence $F_w(0) =
(-1)^{\#_2(w)}$ and $\tilde G_w(0) = 0$; put $G_w := \tilde G_w/X$.

(1) If $\operatorname{Im} w(A) = \operatorname{Im} w'(O)$, then $E := F_w - X G_{w'} \in \Z[X]$ has $E(\sigma) = 0$ and $E(0) =
\pm1$, so $E = \pm 1 + X h$ with $h \in \Z[X]$ and $\sigma \cdot (\mp h(\sigma)) = 1$. A saddle connection perpendicular to
$L_1$ from $A$ to $O$ is a horizontal segment in the unfolding from $A$ to an image $w(O)$, where $w$ is its word.
(2) By Lemma~\ref{lem:heights}, $2\operatorname{Im} g(0) \in \sigma\Z[\sigma]$, so $2F_w(\sigma) - 2\operatorname{Im} g(0) \in \pm2 +
\sigma\Z[\sigma]$; and $F_w - F_{w'}$ has constant term $\pm 2$ when $\#_2(w) - \#_2(w')$ is odd. A saddle connection from $A$
to $A$ ends at $w(A)$, where $w$ is its word, and $\#_2(w)$ is the number of its hits on $L_2$.
\end{proof}

The fan identity~\eqref{eq:fan} is itself an $A$--$O$ coincidence: the half-turns $g_k r_{L_1} r_{L_2} g_k^{-1} \in \Gamma$ about
the poles act on heights by $y \mapsto 2c_k - y$, and their product maps $O$ to a point at height $1 = \operatorname{Im} A$. So
Proposition~\ref{prop:AO}(1) gives a second proof of the arithmetic step below, though not of Proposition~\ref{prop:fans}.
Its consequences for finite partitions are taken up in \cite{FPA}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $n(\alpha) < \infty$ and take the fans of Proposition~\ref{prop:fans}. The prong of $p_{(k)}$, read from $\Lb$,
crosses no fold in its interior, so it unfolds to an ordinary billiard trajectory: a horizontal segment from $L_1$ of
$T$ to a point $g_k(0)$, $g_k \in \Gamma$. Its landing height is $c_k = \operatorname{Im} g_k(0)$. By
Lemma~\ref{lem:heights}, $2c_k \in \sigma\Z[\sigma]$, and \eqref{eq:fan} gives $1 \in \sigma\Z[\sigma]$, i.e.\ $\sigma$
is a unit of $\Z[\sigma]$.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[Rational angles]
If $\alpha = \pi P/(2Q)$ with $P$ even, the same construction gives a compact disc. The chain of
Lemma~\ref{lem:chain} terminates in a horizontal fold, and the beams are finite \cite[Prop.~3.4]{Orph}.
Proposition~\ref{prop:fans} holds: Lemma~\ref{lem:nofix} survives because $2kP \equiv Q$ and $(2k-1)P \equiv Q \pmod{2Q}$
are impossible for $P$ even and $Q$ odd. For $P$ odd one of the two congruences is solvable, so a trajectory can hit $L_2$
or $H$ perpendicularly and retrace itself; $J$ can then have a fixed point and the fans of Proposition~\ref{prop:fans}
need not exist.
Consistently, $\sigma = 2 + \zeta + \bar\zeta = (1 + \zeta)(1 + \bar\zeta)$, with $\zeta = u$ a root of unity of odd
order, and $1 + \zeta = (1 - \zeta^2)/(1 - \zeta)$ is a unit. So the arithmetic of $\sigma$ is what distinguishes the
two regimes; the geometry of the fans is common to both.
\end{remark}

\begin{remark}[What is left]
Theorem~\ref{thm:main} leaves open the irrational angles at which $4\cos^2\alpha$ is a unit of $\Z[4\cos^2\alpha]$, for
instance $\cos\alpha = 1/4$ or $4\cos^2\alpha = (1+\sqrt5)/2$. If $n(\alpha) < \infty$ there, the fans exist, but
$1 \in \sigma\Z[\sigma]$ holds trivially and the argument says nothing. Where it applies, the argument is by contradiction and says
nothing about the beams themselves: how their number grows with the return length, and where the singular heights
accumulate on $L_1$, are open. The unit hypothesis cannot be dropped: at the two
angles of Remark~\ref{rem:tro} the leg carries $8$, respectively $10$, beams (Proposition~\ref{prop:L12}).
There is also an infinite family, proved in \cite{FPA}: for every integer $k \geq 2$ the equation $\cot\alpha \sin 2k\alpha
= 1/2$ has a unique root $\alpha_k \in (\pi/(2k+1), \pi/(2k))$, an irrational multiple of $\pi$, and $n(\alpha_k) = 2$,
the beams being $(0, 1/2)$ and $(1/2, 1)$, each returning to $L_1$ after $4k+1$ reflections; for $k = 2$,
$4\cos^2\alpha_2 = 1 + \sqrt2$. Further families of finite partitions are treated there as well. By Corollary~\ref{cor:twolegs}, at an angle where $\sigma$ is a unit
the other leg carries infinitely many beams unless $4 - \sigma$ is also a unit, i.e.\ unless $(\sigma, 4 - \sigma)$ solves
the unit equation $\varepsilon + \eta = 4$. At $\alpha_2$ and at the two angles of Proposition~\ref{prop:L12}, $4 - \sigma$ is not
a unit (the constant terms of its minimal polynomial are $7$, $5$ and $11$), so $L_2$ carries infinitely many beams there.
The same holds at every finite partition of $L_1$ at an irrational angle that we have computed, including the families of
\cite{FPA} for small parameters: the constant term of the minimal polynomial of $4 - \sigma$ always has absolute value at
least $3$. Among the irrational $\sigma$ for which $\sigma$ and $4 - \sigma$ are both units and the minimal polynomial has degree at
most $4$ and coefficients of absolute value at most $12$, numerically none has finitely many beams on both legs, and only two
have finitely many on one: the roots $1.745898\ldots$ of $x^3 - 6x^2 + 8x - 1$ and $2.713537\ldots$ of $x^3 - 7x^2 + 12x - 1$,
where $L_1$ carries $4$, respectively $6$, beams and $L_2$ appears to carry infinitely many. These are numerical
observations and enter no proof.
Irrational solutions exist: for the root $\sigma = 0.5374\ldots$ of $x^3 - 4x^2 + 1$ both $\sigma$ and $4 - \sigma$ are units,
and $\alpha/\pi \notin \Q$ since the polynomial has a root in $(-1, 0)$. We do not know whether both legs of an irrational
right triangle can carry finitely many beams.
\end{remark}

\begin{remark}[Relation to {\cite{Tro05}}]\label{rem:tro}
In our normalisation, \cite[Lemma~12]{Tro05} asserts $n(\alpha) = \infty$ for $\alpha \in (\pi/4, \pi/3)$: his smaller
angle is our $\pi/2 - \alpha$, and his beam is perpendicular to the leg adjacent to it. \emph{This statement is false at
some angles of the range:} by Proposition~\ref{prop:L12}, at the angles with $\sigma = 4\cos^2\alpha$ the root
$1.688892\ldots$ of $x^3 - 5x^2 + 5x + 1$ ($\alpha = 0.863492\ldots$) and the root $1.262360\ldots$ of
$x^4 - 7x^3 + 15x^2 - 9x - 1$ ($\alpha = 0.974268\ldots$), both irrational multiples of $\pi$, the leg carries exactly
$8$, respectively $10$, beams. Both values of $\sigma$ are units, as Theorem~\ref{thm:main} requires.

The gap is in the concluding step. Suppose the return map is a
finite interval exchange, so that the perpendicular periodic orbits fill a finite union $\mathcal{A}$ of cylinders. The proof
asserts, correctly, that every boundary loop of $\mathcal{A}$ meets the leg, and shows that $\mathcal{A}$ lies on both sides of each saddle
connection along which a loop crosses the leg. The concluding step (``by exhaustion, all of [the component] consists of
perpendicular periodic loops'') needs $\mathcal{A}$ on both sides of \emph{every} saddle connection of such a loop, including
those that do not meet the leg, and this case is not addressed. In the folded surface $\Dinf$ these correspond to the
links of a chain of saddle connections from $O$ to $A$ bounding the fans of Proposition~\ref{prop:fans}. At the two
angles above the step must fail, since $\mathcal{A}$ has finite area and the invariant surface infinite area. Numerically
($60$-digit boundary data, leaves traced for $10^8$ bounces) it fails on exactly two saddle connections from $O$ to $A$,
on the boundary of the outermost cylinder of $\mathcal{A}$; no leaf just across them closed or returned to $L_1$ perpendicularly.
This is a numerical observation; it enters no proof. We do not know whether those leaves are periodic, i.e.\ whether the
statement of \cite[Thm.~3]{Tro05} holds at these angles. Is the region across a minimal component? In the same
configuration at the rational angle $\alpha = 4\pi/15$ it is: this is Delecroix and R\"uth's counterexample to
Boshernitzan's conjecture \cite{DR22}.

The statement of \cite[Thm.~3]{Tro05} is that every nonsingular orbit in the invariant surface, other than the escape
orbit, is periodic. Its proof obtains this from a stronger conclusion, that the perpendicular periodic cylinders fill the
invariant surface (also (iii) of the abstract of \cite{Tro05}), using the step above together with further cases. The
stronger conclusion is false on a dense set of angles in this range, where the surface also contains a cylinder of
non-perpendicular periodic paths \cite[Thm.~6.1 and Rem.~6.10]{MirA}. Those cylinders are periodic, so they do not
contradict the statement. One of them shows that the step itself fails at an angle where the conclusion of Lemma~12
holds. At $\cos 2\alpha = (1 - \sqrt7)/4$ the cylinder of \cite[Rem.~6.10]{MirA} has period $944$,
and one of its strips leaves $L_1$ between the heights $0.1007262$ and $0.1017763$ at the angle $0.848062$ from the
normal, turned towards $A$. The adjacent strip, between the heights $0.0982543$ and $0.1007262$ in the same direction,
belongs to a perpendicular periodic cylinder of period $7338$, so the two cylinders share a boundary saddle connection.
Both cylinders, and the common boundary, are certified in exact arithmetic in $\Q(2\cos\alpha)$; the code and the two
words, of $944$ and $7338$ letters, are deposited (Appendix~\ref{app:codes}). Here $4\cos^2\alpha = (5 - \sqrt7)/2$ is not
a unit, so $n(\alpha) = \infty$ by Theorem~\ref{thm:main}; the example contradicts the step and the stronger conclusion,
not the statement of \cite[Thm.~3]{Tro05}. At the two unit angles above the stronger conclusion fails too, since the
perpendicular cylinders have finite total area; whether the statement holds there is the question left open above.
\end{remark}

\section*{Acknowledgements}
I thank Serge Troubetzkoy for his comments on Remark~\ref{rem:tro}.

\appendix
\section{The two finite partitions}\label{app:codes}
\begin{proposition}[computer-assisted]\label{prop:L12}
Let $\sigma$ be the root $1.688892\ldots$ of $x^3 - 5x^2 + 5x + 1$, resp.\ the root $1.262360\ldots$ of
$x^4 - 7x^3 + 15x^2 - 9x - 1$, and let $\alpha \in (\pi/4, \pi/3)$ with $4\cos^2\alpha = \sigma$. Then $\alpha/\pi \notin \Q$,
$\sigma$ is a unit of $\Z[\sigma]$, and $n(\alpha) = 8$, resp.\ $10$: the beams are the intervals $(b_{k-1}, b_k)$ listed
below, with the words listed.
\end{proposition}

\begin{proof}
Each polynomial has a root in $(-1, 0)$, while every conjugate of $2 + 2\cos 2\pi r$, $r \in \Q$, lies in $[0, 4]$; so
$\alpha/\pi \notin \Q$. The constant terms are $\pm 1$, so $\sigma$ is a unit. Along a fixed word the position of each hit
on its side is affine in $s$, with coefficients in $\Q(\sigma, \sin 2\alpha)$, so the set of $s$ realising the word up to
and including its first perpendicular return to $L_1$ is an interval cut out by finitely many linear inequalities. For
each listed word this interval was computed exactly: every equality is decided in $\Q(\sigma, \sin 2\alpha)$ and every
sign by an interval enclosure that excludes $0$. It is the listed interval $(b_{k-1}, b_k)$, the last letter is the only
perpendicular hit on $L_1$, and consecutive intervals share their end points exactly, with $b_0 = 0$ and $b_n = 1$. So
these $n$ intervals are maximal intervals of constant word whose closures cover $[0, 1]$, i.e.\ they are all the beams.
\end{proof}

We list the end points $0 = b_0 < b_1 < \dots < b_n = 1$ (heights $s$ as in Definition~\ref{def:n}, with decimal values)
and, for each beam, its number of reflections and its word $w(s)$: the sides hit, with $L = L_1$, $M = L_2$, $H$ the
hypotenuse, the last letter being the perpendicular return to $L_1$. As Proposition~\ref{prop:fans} requires, the beams
pair into fans: $b_{2k-1} = (b_{2k-2} + b_{2k})/2$.

\emph{Code availability.} The programs and their outputs are deposited at \url{https://github.com/josh-boorstein/billiards},
directory \texttt{beam\_note/}, whose manifest maps each one to the statement it supports: the exact certificates of
Proposition~\ref{prop:L12}, the generation and re-check of the list below, and the two cylinders of period $944$ and $7338$ in
Remark~\ref{rem:tro}, with their words. \texttt{run\_all.py} reruns them and checks every figure printed here. The version
used here is release v1.5, archived at Zenodo as \href{https://doi.org/10.5281/zenodo.24567899}{doi:10.5281/zenodo.24567899}.

\medskip\noindent\emph{First angle:} $\sigma = 1.688892183\ldots$ is the root of $\sigma^{3} - 5 \sigma^{2} + 5 \sigma + 1 = 0$, $\alpha = 0.863492245\ldots$, $n(\alpha) = 8$. End points:
\[\begin{array}{ll}
b_{0} = 0 & (0) \\
b_{1} = (\sigma^{2} - 2 \sigma + 1)/2 & (0.2372862) \\
b_{2} = \sigma^{2} - 2 \sigma + 1 & (0.4745724) \\
b_{3} = (- 3 \sigma^{2} + 11 \sigma - 9)/2 & (0.5103718) \\
b_{4} = - 4 \sigma^{2} + 13 \sigma - 10 & (0.5461712) \\
b_{5} = (- 4 \sigma^{2} + 14 \sigma - 11)/2 & (0.6175317) \\
b_{6} = \sigma - 1 & (0.6888922) \\
b_{7} = \sigma/2 & (0.8444461) \\
b_{8} = 1 & (1)
\end{array}\]
\begin{itemize}\setlength\itemsep{1pt}\small\raggedright
\item[1.] $(b_{0}, b_{1})$, $13$ reflections: \texttt{HMHLHMLHLH\,\allowbreak MHL}
\item[2.] $(b_{1}, b_{2})$, $13$ reflections: \texttt{HMHLHLMHLH\,\allowbreak MHL}
\item[3.] $(b_{2}, b_{3})$, $57$ reflections: \texttt{HMHLHLMHLM\,\allowbreak HMHLHLMHML\,\allowbreak HLMHMLHMLH\,\allowbreak LMHMLHLMHM\,\allowbreak LHLHMHMLHM\,\allowbreak LHLHMHL}
\item[4.] $(b_{3}, b_{4})$, $57$ reflections: \texttt{HMHLHLMHLM\,\allowbreak HMHLHLMHML\,\allowbreak HLMHMLHLMH\,\allowbreak LMHMLHLMHM\,\allowbreak LHLHMHMLHM\,\allowbreak LHLHMHL}
\item[5.] $(b_{4}, b_{5})$, $63$ reflections: \texttt{HMHLHLMHLM\,\allowbreak HMHLHLMHML\,\allowbreak HLMHMLHLMH\,\allowbreak LMHMLHLMHM\,\allowbreak LHLMHMLHLH\,\allowbreak MHMLHMLHLH\,\allowbreak MHL}
\item[6.] $(b_{5}, b_{6})$, $63$ reflections: \texttt{HMHLHLMHLM\,\allowbreak HMHLHLMHML\,\allowbreak HLMHMLHLMH\,\allowbreak MLHMLHLMHM\,\allowbreak LHLMHMLHLH\,\allowbreak MHMLHMLHLH\,\allowbreak MHL}
\item[7.] $(b_{6}, b_{7})$, $5$ reflections: \texttt{HMLHL}
\item[8.] $(b_{7}, b_{8})$, $5$ reflections: \texttt{HLMHL}
\end{itemize}
\medskip\noindent\emph{Second angle:} $\sigma = 1.262359695\ldots$ is the root of $\sigma^{4} - 7 \sigma^{3} + 15 \sigma^{2} - 9 \sigma - 1 = 0$, $\alpha = 0.974267846\ldots$, $n(\alpha) = 10$. End points:
\[\begin{array}{ll}
b_{0} = 0 & (0) \\
b_{1} = (- \sigma^{3} + 4 \sigma^{2} - \sigma - 3)/2 & (0.05010624) \\
b_{2} = - \sigma^{3} + 4 \sigma^{2} - \sigma - 3 & (0.1002125) \\
b_{3} = (- 14 \sigma^{3} + 61 \sigma^{2} - 45 \sigma - 12)/2 & (0.1187921) \\
b_{4} = - 13 \sigma^{3} + 57 \sigma^{2} - 44 \sigma - 9 & (0.1373718) \\
b_{5} = (- 17 \sigma^{3} + 74 \sigma^{2} - 55 \sigma - 14)/2 & (0.1476279) \\
b_{6} = - 4 \sigma^{3} + 17 \sigma^{2} - 11 \sigma - 5 & (0.1578841) \\
b_{7} = (- 4 \sigma^{3} + 17 \sigma^{2} - 10 \sigma - 6)/2 & (0.2101219) \\
b_{8} = \sigma - 1 & (0.2623597) \\
b_{9} = \sigma/2 & (0.6311798) \\
b_{10} = 1 & (1)
\end{array}\]
\begin{itemize}\setlength\itemsep{1pt}\small\raggedright
\item[1.] $(b_{0}, b_{1})$, $31$ reflections: \texttt{HMHLHLHMHL\,\allowbreak HLMHLMHMLH\,\allowbreak LHMHLHLHMH\,\allowbreak L}
\item[2.] $(b_{1}, b_{2})$, $31$ reflections: \texttt{HMHLHLHMHL\,\allowbreak HLMHMLHMLH\,\allowbreak LHMHLHLHMH\,\allowbreak L}
\item[3.] $(b_{2}, b_{3})$, $145$ reflections: \texttt{HMHLHLHMHL\,\allowbreak HLMHMLHMLH\,\allowbreak LHMHLHLMHM\,\allowbreak LHLMHLMHML\,\allowbreak HLHMHLHLMH\,\allowbreak LHMHLHLMHL\,\allowbreak MHMLHLHMHL\,\allowbreak HMLHLHMHLH\,\allowbreak LMHMLHMLHL\,\allowbreak HMHLHMLHLH\,\allowbreak MHLHLMHMLH\,\allowbreak MLHLMHMLHL\,\allowbreak HMHLHLMHLM\,\allowbreak HMLHLHMHLH\,\allowbreak LHMHL}
\item[4.] $(b_{3}, b_{4})$, $145$ reflections: \texttt{HMHLHLHMHL\,\allowbreak HLMHMLHMLH\,\allowbreak LHMHLHLMHM\,\allowbreak LHLMHLMHML\,\allowbreak HLHMHLHLMH\,\allowbreak LHMHLHLMHL\,\allowbreak MHMLHLHMHL\,\allowbreak HLMHLHMHLH\,\allowbreak LMHMLHMLHL\,\allowbreak HMHLHMLHLH\,\allowbreak MHLHLMHMLH\,\allowbreak MLHLMHMLHL\,\allowbreak HMHLHLMHLM\,\allowbreak HMLHLHMHLH\,\allowbreak LHMHL}
\item[5.] $(b_{4}, b_{5})$, $169$ reflections: \texttt{HMHLHLHMHL\,\allowbreak HLMHMLHMLH\,\allowbreak LHMHLHLMHM\,\allowbreak LHLMHLMHML\,\allowbreak HLHMHLHLMH\,\allowbreak LHMHLHLMHL\,\allowbreak MHMLHLHMHL\,\allowbreak HLMHLHMHLH\,\allowbreak LMHMLHMLHL\,\allowbreak HMHLHMLHLH\,\allowbreak MHLHLMHMLH\,\allowbreak MLHLHMHLHM\,\allowbreak LHLHMHLHLM\,\allowbreak HMLHMLHLMH\,\allowbreak MLHLHMHLHL\,\allowbreak MHLMHMLHLH\,\allowbreak MHLHLHMHL}
\item[6.] $(b_{5}, b_{6})$, $169$ reflections: \texttt{HMHLHLHMHL\,\allowbreak HLMHMLHMLH\,\allowbreak LHMHLHLMHM\,\allowbreak LHLMHLMHML\,\allowbreak HLHMHLHLMH\,\allowbreak LHMHLHLMHL\,\allowbreak MHMLHLHMHL\,\allowbreak HLMHLHMHLH\,\allowbreak LMHLMHMLHL\,\allowbreak HMHLHMLHLH\,\allowbreak MHLHLMHMLH\,\allowbreak MLHLHMHLHM\,\allowbreak LHLHMHLHLM\,\allowbreak HMLHMLHLMH\,\allowbreak MLHLHMHLHL\,\allowbreak MHLMHMLHLH\,\allowbreak MHLHLHMHL}
\item[7.] $(b_{6}, b_{7})$, $67$ reflections: \texttt{HMHLHLHMHL\,\allowbreak HLMHMLHMLH\,\allowbreak LHMHLHLMHM\,\allowbreak LHLMHLMHML\,\allowbreak HLHMHLHLMH\,\allowbreak LMHMLHLHMH\,\allowbreak LHLHMHL}
\item[8.] $(b_{7}, b_{8})$, $67$ reflections: \texttt{HMHLHLHMHL\,\allowbreak HLMHMLHMLH\,\allowbreak LHMHLHLMHM\,\allowbreak LHMLHLMHML\,\allowbreak HLHMHLHLMH\,\allowbreak LMHMLHLHMH\,\allowbreak LHLHMHL}
\item[9.] $(b_{8}, b_{9})$, $5$ reflections: \texttt{HMLHL}
\item[10.] $(b_{9}, b_{10})$, $5$ reflections: \texttt{HLMHL}
\end{itemize}

\section*{Use of AI}
This note --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The exact computations (Proposition~\ref{prop:L12} and the
period-$944$ example of Remark~\ref{rem:tro}) are done by the code deposited with the note (Appendix~\ref{app:codes}); the
$60$-digit traces in Remark~\ref{rem:tro} are numerical observations and enter no proof. The author has read parts of it in detail and takes responsibility for its content.

\end{document}